\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={An Elementary Upper Bound for Schütte's Tournament Problem},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\J}{\mathcal J}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\DeclareMathOperator{\Span}{span}
\title{An Elementary Upper Bound for Sch\"utte's Tournament Problem}
\author{Samuel Korsky}
\date{December 29, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent Sch\"utte asked for the least number $f(n)$ of players in a tournament in which every set of $n$ players is beaten by some other player. We prove that $f(n)=O(n^{5/3}2^n)$, improving the upper bound of order $n^2 2^n$ due to Erd\H{o}s.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Can we join each pair of towns by a one-way road so that for any $n$ towns there is another with a road to each of them? For $n=2$ one can take seven towns, numbered modulo $7$, and draw roads from $i$ to $i+1,i+2,i+4$. Indeed, every nonzero residue modulo $7$ occurs as a difference of two of $1,2,4$.

Erd\H{o}s~\cite{erdos} used this example to introduce a question put to him by Sch\"utte. A \emph{tournament} is an orientation of a complete graph. Write $x\to y$ if $x$ beats $y$, and call $x$ a \emph{witness} for $S$ if $x\to y$ for every $y\in S$. The tournament has \emph{property $S_n$} if every $n$-element set has a witness. Sch\"utte asked whether such tournaments exist for every $n$ and, if so, how small they can be. Write $f(n)$ for the least possible order, requiring the tournament to have at least $n$ vertices.

\begin{theorem}\label{thm:main}
There is an absolute constant $C$ such that for every integer $n\ge 2$,
\[
 f(n)\le C n^{5/3}2^n.
\]
\end{theorem}

In 1963, Erd\H{o}s~\cite{erdos} answered the existence question by orienting the edges independently at random. He showed that
\[
 2^{n+1}-1\le f(n)\le (\log 2+o(1))n^2 2^n.
\]
The lower bound gives the correct values $f(1)=3$ and $f(2)=7$. In 1965, E.~Szekeres and G.~Szekeres~\cite{szekeres} proved that $f(3)=19$ and that
\[
 f(n)\ge (n+2)2^{n-1}-1.
\]
This left a factor of order $n$ between the bounds. Erd\H{o}s asked for an improvement and returned to the problem in 1982~\cite[p.~70]{erdos82}. It appears as Problem~\href{https://www.erdosproblems.com/902}{902} in the Erd\H{o}s problems database.

\begin{samepage}
Here is a short proof of the lower bound. In a tournament with $S_n$, any set of at most $n$ vertices has a witness, by extending it to an $n$-set. Any $n-1$ vertices must in fact have at least $n+1$ witnesses. Otherwise we could choose a vertex beating all their witnesses and add it as the last target, leaving no witness. Now start with the empty set and successively choose a target of maximum outdegree among the current witnesses. If there are $r$ witnesses, at most $(r-1)/2$ remain after this choice. Thus a tournament of order $N$ must satisfy
\[
                  n+1\le (N+1)2^{-(n-1)}-1.
\]
\par\end{samepage}

Graham and Spencer~\cite{grahamspencer} gave an explicit construction in 1971. For a prime $p\equiv 3\pmod 4$, orient $i\to j$ in $\F_p$ if $j-i$ is a nonzero square. This gives the seven-town example when $p=7$. Using a character sum estimate, they obtained tournaments with property $S_n$ of order $O(n^2 4^n)$. More recently, Mukunda~\cite{mukunda} announced an improvement in the constant in the lower bound of order $n2^n$. For a variant involving several tournaments on the same vertex set, see Jeffries~\cite{jeffries}.

The problem also has a formulation in terms of domination. A set dominates a tournament if each vertex outside it loses to some member of the set. Thus an $n$-set is dominating precisely when it has no witness. If $\gamma(N)$ is the largest domination number of an $N$-vertex tournament, then $\gamma(N)>n$ if and only if $N\ge f(n)$, since one may add vertices losing to every old vertex. Theorem~\ref{thm:main} therefore gives
\[
 \gamma(N)\ge \log_2 N-\tfrac53\log_2\log_2 N-O(1),
\]
improving the coefficient of $\log_2\log_2 N$ from $2$ to $5/3$.

In a uniform random tournament of order $N$, let $Z$ count the $n$-sets without a witness. Each vertex outside a given set beats it with probability $2^{-n}$, independently of the other outside vertices. Hence
\begin{equation}\label{eq:erdos}
 \E[Z]=\binom Nn(1-2^{-n})^{N-n}.
\end{equation}
For $N\sim c n^2 2^n$ the natural logarithm of~\eqref{eq:erdos} is $(\log 2-c+o(1))n^2$. Taking $c>\log 2$ gives Erd\H{o}s's upper bound.

In fact, if $0<c<\log 2$ the random tournament fails to have $S_n$ with probability tending to one. To see this, put $r=2^{-n}$ and $u=(1-r)^{N-n}$. For two $n$-sets meeting in $j$ vertices the probability that neither has a witness is at most
\[
 (1-2r+2^jr^2)^{N-2n+j},
\]
by considering just the vertices outside their union. This is at most $(1+o(1))u^2$ uniformly for $j\le (1-\delta)n$, for any fixed $\delta>0$. For larger $j$ use the bound $u$. Two independent uniform $n$-sets have intersection larger than $(1-\delta)n$ with probability at most $2^n(n/N)^{(1-\delta)n}=o(u)$ if $(1-\delta)\log 2>c$. Thus $\E[Z^2]\le(1+o(1))\E[Z]^2$, and the result follows from Chebyshev's inequality.

\subsection{The idea of the proof}

Take $p\asymp n^{2/3}$. At order $np2^n$ the failure probability for one set in~\eqref{eq:erdos} is exponentially small in $np$. We aim to retain this estimate and reduce the number of different events from $2^{\Theta(n^2)}$ to $2^{O(np)}$ in the main case.

Put the vertices into groups, each a binary vector space. Suppose for now that the $n$ targets are in distinct groups. In a group of dimension $d=n-O(p)$ with label $w$, the condition that $u$ be a witness will take the form
\[
                             Au=c+Tw.
\]
Here $A,T$ are linear maps and $c$ is a uniform binary vector of length $n$, chosen independently for each candidate group. The block of the candidate and the target groups determine $A$, and the choice of a vertex in each target group determines $T$. If $A$ is injective, a group supplies a witness with probability $2^{d-n}$. With $np2^{n-d}$ such groups we recover the desired mean of $np$.

Now suppose several groups use the same maps $A,T$, with $A$ injective and their labels in a $p$-dimensional space. Replacing $T$ by $T+AX$ translates the solution in each group by $Xw$. Thus we need only record $T$ modulo the image of $A$, at a cost of $p(n-d)=O(p^2)$ bits for all these groups together.

With $O(n/p)$ blocks of groups this costs $O(np)$ bits. The difficulty is that as the targets vary, so does the kernel of $A$. We therefore vary the domain of $A$ within each block. Lemma~\ref{lem:count} shows that the cost per block is still $O(p^2)$, and Lemma~\ref{lem:rank} gives injectivity for all the lists we need. Two auxiliary sets of vertices take care of the exceptions, for instance when too many targets lie in the same group.

\section{The linear systems}
\label{sec:linear}

We work over $\F_2$ and take $n$ sufficiently large. Erd\H{o}s's result handles the remaining values of $n$. Put
\[
                    g=32\lceil n^{1/3}\rceil,\qquad p=g^2.
\]
Take $g$ blocks of $p$ sites each and write $z(i)$ for the block containing site $i$. The number of sites is $Q=gp=g^3$. Thus $Q\asymp n$, with $Q\ge 2^{15}n$ to give us room in the union bounds.

A block $z$ has label space $W_z=\F_2^p$. Put $W=\bigoplus_z W_z$, of dimension $Q$. At each site $i$ we have a linear map $U_i\colon\F_2^g\to W_{z(i)}$. A group at that site has a local label $\ell\in\F_2^g$ and a label $w=U_i\ell$ in $W$. Thus at a given site we use only $g$ bits to specify a label.

For $0\le d\le n$ let $V_d$ be the subspace of $V=\F_2^{n+g}$ supported on the first $d+g$ coordinates. At site $i$ all groups of dimension $d$ are copies of the same $d$-dimensional subspace $H_{i,d}\le V_d$.

\begin{lemma}\label{lem:count}
Fix a linear map $A\colon V_d\to\F_2^a$ and a nonempty set of sites $i$ in block $z$ with $A|_{H_{i,d}}$ injective. For any linear $T\colon W_z\to\F_2^a$ we can record whether
\[
                  Au=c+TU_i\ell,\qquad u\in H_{i,d},
\]
is soluble, simultaneously for these sites and all $\ell\in\F_2^g$, $c\in\F_2^a$, using at most
\begin{equation}\label{eq:bits}
                        p(a-d)+p^2\quad\text{bits}.
\end{equation}
\end{lemma}

\begin{proof}
Fix one such site $i_0$ and a complement of $AH_{i_0,d}$ in $\F_2^a$. Projecting onto the two summands gives a unique decomposition $T=T_0+AX$, with $T_0$ taking values in the complement and $X$ taking values in $H_{i_0,d}$. Since $\dim AH_{i_0,d}=d$, we can record $T_0$ in $p(a-d)$ bits.

At each selected site $i$ also record the map $\ell\mapsto XU_i\ell+H_{i,d}$ into $V_d/H_{i,d}$. Both the domain and the codomain of this map have dimension $g$, so this costs $g^2=p$ bits per site. These records suffice because the substitution $v=u+XU_i\ell$ reduces the question to whether $Av=c+T_0U_i\ell$ has a solution in the recorded coset.
\end{proof}

The two terms of~\eqref{eq:bits} explain the exponent $5/3$. When $a-d$ is of order $p$, we can afford $p^2$ bits per block, or $p$ bits per site. The correction at each site takes $g^2$ bits, and we need $gp$ of order $n$. Equating $g^2$ with $p$ gives $p\asymp n^{2/3}$, hence $np\asymp n^{5/3}$.

\subsection{Obtaining injectivity}

For each block $z$ we use a linear map $D_z\colon W\to V$. Given a list $I$ of pairs $(i,\ell)$, possibly with repetitions, let $A_z(I)$ have rows $(D_zU_i\ell)^\top$ in list order. Count the independent local labels separately at each site by putting
\[
              \lambda(I)=\sum_i\dim\Span\{\ell:(i,\ell)\in I\}.
\]

\begin{lemma}\label{lem:rank}
The maps $U_i,D_z$ and spaces $H_{i,d}$ may be chosen so that the following holds for every $0\le d\le n$ and every list $I$ of length at most $n$. If there are at most $p/2$ entries in each block and $\lambda(I)\ge d+3p/2$, then at least $3Q/4$ sites $i$ have $A_{z(i)}(I)$ injective on $H_{i,d}$.
\end{lemma}

\begin{proof}
The number of choices of $d$ and $I$ is at most $(n+1)^2(Q2^g)^n\le 2^{2ng}$ for large $n$. We take three successive union bounds over these choices, using $p^2=Qg\ge 2^{15}ng$.

\emph{The labels.} Choose the $U_i$ independently and uniformly. For a fixed list retain a basis of its local labels at each site. Each $U_i$ takes the basis at its site to independent uniform vectors in its block space. The resulting $\lambda(I)$ vectors are independent across sites as well. Expose them one at a time. The chance that the next vector lies in the span of its predecessors is at most $2^{-p/2}$, since the preceding vectors in its own block span at most $p/2$ dimensions and the other blocks are in direct sum with it. Summing over at most $2^n$ choices of $p/2$ such positions, the probability of losing at least $p/2$ dimensions is at most $2^{n-p^2/4}$. We may therefore fix the $U_i$ so that every list under consideration has labels spanning at least $d+p$ dimensions in $W$.

\emph{The blocks.} Choose the $D_z$ independently and uniformly. Fix $d,I$ and a block $z$. Select $d+p$ linearly independent labels in the list. The corresponding rows of $A_z(I)$ restricted to $V_d$ are independent random vectors, each uniform in $\F_2^{d+g}$. The probability that the kernel on $V_d$ has dimension at least $j=g/2$ is at most
\[
                  2^{(d+g)j}2^{-(d+p)j}\le 2^{-pg/4}.
\]
Indeed there are at most $2^{(d+g)j}$ ordered lists of $j$ linearly independent vectors, and each random row kills such a list with probability $2^{-j}$. Call a block bad for $d,I$ if its kernel on $V_d$ has dimension at least $g/2$. The $D_z$ are independent, so the probability of at least $g/8$ bad blocks is at most $2^{g-p^2/32}$. Hence we can fix the $D_z$ so that for every $d,I$ under consideration fewer than $g/8$ blocks are bad.

\emph{The sites.} Choose each $H_{i,d}$ independently and uniformly among the $d$-dimensional subspaces of $V_d$. A given nonzero vector belongs to it with probability $(2^d-1)/(2^{d+g}-1)\le 2^{-g}$. In a block where the kernel has dimension less than $g/2$, the probability of a nonzero intersection at a site is therefore at most $2^{-g/2}$. By independence across sites the probability of at least $Q/8$ such failures in these blocks is at most $2^{Q-Qg/16}$. A last union bound over $d,I$ proves the lemma, since the discarded blocks contain at most $Q/8$ sites.
\end{proof}

\section{The tournament}
\label{sec:tournament}

Fix the maps and subspaces of Lemma~\ref{lem:rank}. Our tournament has a main part $A$ and two auxiliary parts $B$ and $E$. Every vertex of a group in $A$ has the same outcome against a given auxiliary vertex. This helps an auxiliary vertex beat sets with many targets in a common group. It also means that a single loss to an auxiliary target rules out a whole group of candidates.

With $b$ targets in $B$, we may need to try roughly $2^b$ groups just to beat those targets. We therefore use several levels, decreasing the dimension by $4p$ for every additional $p$ targets in $B$ until the groups become singletons.

\subsection{The main part}

Let $K$ be a large positive integer to be chosen at the end of the proof. For each integer $0\le x\le g$ put
\[
           s_x=\min\{4(x+1)p,n\},\qquad d_x=n-s_x.
\]
At level $x$, for each site $i$ and each $\ell\in\F_2^g$, take $Kp2^{s_x-x-g}$ groups of dimension $d_x$ with local label $\ell$. There are more than $2n$ such groups for each triple $(x,i,\ell)$ since $s_x-x-g\ge 4p-2g$ for large $n$. The number of vertices at level $x$ is $Q2^g\cdot Kp2^{s_x-x-g}\cdot 2^{d_x}=KQp2^{n-x}$. Thus $|A|\le 2KQp2^n$.

Write $i_j,\ell_j,x_j$ for the site, local label and level of group $j$, and put $z_j=z(i_j)$ and $w_j=U_{i_j}\ell_j$. Its vertices are the pairs $(j,u)$ with $u\in H_{i_j,d_{x_j}}$. Orient the edges within each group arbitrarily. For each unordered pair of distinct groups take an independent fair bit $c_{jr}$, with $c_{rj}=1-c_{jr}$. Set
\begin{equation}\label{eq:edge}
            (j,u)\to(r,v)\quad\Longleftrightarrow\quad
            u\cdot D_{z_j}w_r+v\cdot D_{z_r}w_j=c_{jr}.
\end{equation}
Interchanging the two vertices keeps the left side of the equation fixed and complements the right side. When $(j,u)$ is the prospective witness, the first term gives a row of the matrix in Lemma~\ref{lem:rank}, and the second depends linearly on the label $w_j$ as in Lemma~\ref{lem:count}.

\subsection{The auxiliary parts}

For each block $z$ take a separate set $B_z$ of $2^n$ vertices and put $B=\bigcup_z B_z$. Take $|E|=2^n$. The total order is
\[
                         N\le (2KQp+g+1)2^n=O(n^{5/3}2^n).
\]
The biases go in a cycle. Most groups in $A$ have a small advantage against a given vertex of $B$. Vertices of $B$ have an advantage against $E$, and vertices of $E$ are particularly likely to beat high levels of $A$. We use the elementary inequality
\begin{equation}\label{eq:bias}
                2-2^r\ge 2^{-2r}\qquad(0\le r\le 1/4),
\end{equation}
which follows by convexity of $2^r+2^{-2r}$ and checking the endpoints. Thus if one direction has probability $2^{-1+r}$, the other has probability at least $2^{-1-2r}$.

All choices below are independent except for the sharing explicitly specified. Orient edges within $B$ and within $E$ by fair coins. A vertex of $B$ beats a vertex of $E$ with probability $2^{-1+1/4}$.

A vertex of $B_z$ beats a group in block $z$ with probability $2^{-1+1/g}$. A group in any other block beats this vertex with probability $2^{-1+32/p}$. Each comparison uses a fresh coin.

For each $v\in E$ and site $i$ take a uniform linear form $f_{v,i}$ on $\F_2^g$. The vertex $v$ beats group $j$ if $f_{v,i_j}(\ell_j)=0$ or if an extra coin for $(v,j)$ succeeds. The success probability of this coin is
\[
                      2^{\rho_{x_j}}-1,\qquad \rho_y=\frac{y}{4g}.
\]
The forms let $v$ exploit linear dependencies among the local labels at each site. The extra coins favour $v$ against groups at high levels, which will take more bits to specify.

\subsection{Which sets need a witness in the main part?}

Fix an $n$-set $S$ of targets. Write $a,b,e$ for its sizes in $A,B,E$. Let $\J$ be the set of groups meeting $S$, let $m=|\J|$ and let $h=a-m$. Thus $h$ counts the extra targets in groups already occupied. Write $m_z$ for the number of occupied groups in block $z$. Form the list $I$ of the pairs $(i_j,\ell_j)$ of the targets in $A$, one entry per vertex, ordered by group. Put
\begin{equation}\label{eq:level}
                  x=\lfloor b/p\rfloor,\qquad q=(x+1)p.
\end{equation}
We have $x\le g$ and $xp\le b<q$. We will search at level $x$.

Call $S$ \emph{ordinary} if it satisfies both
\begin{equation}\label{eq:ordinaryB}
                  h,e\le g/16,\qquad \max_z m_z\le p/2
\end{equation}
and
\begin{equation}\label{eq:ordinaryE}
              a-\lambda(I)\le q,\qquad \sum_{j\in\J}\rho_{x_j}\le q.
\end{equation}

The bounds on $h,e$ leave us room to choose a local label. The bounds on $m_z$ and $a-\lambda(I)$ will let us apply Lemma~\ref{lem:rank}. The last inequality in~\eqref{eq:ordinaryE} will be used only in the final count.

\begin{lemma}\label{lem:aux}
With probability $1-o(1)$ every set which is not ordinary has a witness in $B\cup E$.
\end{lemma}

\begin{proof}
For $v\in B_z\setminus S$, the $a$ targets in $A$ require just $m=a-h$ wins. There are $m_z$ comparisons in its own block. Using~\eqref{eq:bias} for the others gives
\[
 \Pr[v\text{ beats }S]\ge 2^{-n+h+e/4+m_z/g-64n/p}.
\]
If~\eqref{eq:ordinaryB} fails, this is at least $2^{-n+g/128}$ for some $z$, since one of $h,e/4,m_z/g$ exceeds $g/64$ and $64n/p\le g/512$.

For $v\in E\setminus S$ let $O$ be the set of occupied groups for which its extra coin succeeds. To beat the remaining groups its forms must vanish on a list of local labels of rank at most $\lambda(I)$ and at most $m-|O|$. Conditional on $O$, the probability of this is therefore at least both $2^{-\lambda(I)}$ and $2^{-m+|O|}$. Since
\[
                      \E\left[2^{|O|}\right]=\prod_{j\in\J}2^{\rho_{x_j}},
\]
the comparisons within $E$ and against $B$ give
\[
 \Pr[v\text{ beats }S]\ge
 2^{-n-b/2}\max\left\{2^{a-\lambda(I)},\,2^{h+\sum_{j\in\J}\rho_{x_j}}\right\}.
\]
If~\eqref{eq:ordinaryE} fails, this exceeds $2^{-n+q/2}$ since $b<q$.

In either case we have at least $2^n-n$ independent trials in the chosen part with success probability at least $2^{-n+g/128}$ for large $n$. A union bound over all sets gives failure probability at most $N^n\exp(-2^{g/128-1})=o(1)$.
\end{proof}

\section{Finding a witness in the main part}
\label{sec:search}

We will expose the forms $f_{v,i}$ first. A candidate group at site $i$ with local label $\ell$ can beat the targets $v\in E$ only if $f_{v,i}(\ell)=1$ for all of them. Also, beating two targets in a common group will require a homogeneous linear equation on $U_i\ell$, since the two comparisons use the same bit in~\eqref{eq:edge}. We impose both conditions at once.

\begin{lemma}\label{lem:forms}
With probability $1-o(1)$ the following holds for all $h\le g/16$, all linear maps $F\colon W\to\F_2^h$ and all sets $Y\subseteq E$ of size $e\le g/16$. At least $7Q/8$ sites $i$ admit $2^{g-h-e}$ or more solutions $\ell\in\F_2^g$ of
\begin{equation}\label{eq:labels}
                 FU_i\ell=0,\qquad f_{v,i}(\ell)=1\quad(v\in Y).
\end{equation}
\end{lemma}

\begin{proof}
Fix $F,Y$. At site $i$ the kernel of $FU_i$ has dimension at least $g-h$. Unless a nonzero combination of the $e$ forms vanishes on this kernel, the map they define on it is onto $\F_2^e$, giving the required number of solutions. Each nonzero combination is a uniform linear form. The probability that some such combination vanishes on the kernel is at most $2^{e+h-g}\le 2^{-7g/8}$. The trials at different sites are independent, so the probability that at least $Q/8$ sites fail is at most $2^{Q-7Qg/64}$. Since $\dim W=Q$ and $|E|=2^n$, there are at most $(g+1)^2 2^{g(Q+n)/16}$ choices of $h,F,Y$. The result follows since $Q\ge 2^{15} n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix any outcome of the forms satisfying Lemma~\ref{lem:forms}. We have exposed no other choices. In particular, we do not condition on the conclusion of Lemma~\ref{lem:aux}.

Fix an ordinary $S$ and use the notation of~\eqref{eq:level}. Put $d=d_x$ and $s=s_x$. For each block $z$ write $A_z=A_z(I)|_{V_d}$. At least $3Q/4$ sites $i$ have $A_{z(i)}$ injective on $H_{i,d}$. This is automatic if $d=0$. Otherwise $d=n-4q$ and
\[
       \lambda(I)\ge a-q=n-b-e-q\ge n-2q-g/16\ge d+3p/2.
\]
Apply Lemma~\ref{lem:rank} after keeping one entry per occupied group. This preserves $\lambda(I)$ and the kernels, and gives at most $p/2$ entries per block.

\emph{The equations for a witness.} Consider a group $r\notin\J$ at level $x$ in block $z$. Index the coordinates of $\F_2^a$ by the targets in $A$ in the order used for $I$. Define $T\colon W\to\F_2^a$ by
\[
                         (Tw)_{(j,y)}=y\cdot D_{z_j}w .
\]
For a vertex $(r,u)$ to beat all these targets, equation~\eqref{eq:edge} says precisely that
\begin{equation}\label{eq:system}
                A_z u=c_r+Tw_r,\qquad u\in H_{i_r,d},
\end{equation}
where $c_r$ has entry $c_{rj}$ at each target in group $j$. The vector $c_r$ is uniform on the $m$-dimensional subspace of $\F_2^a$ of vectors constant within each occupied group. The image of $A_z$ lies in the same subspace since rows belonging to one group are equal.

For $Tw_r$ to lie there too, its entries within each occupied group must agree. Subtracting the first entry in each such group from the others gives $h$ homogeneous linear conditions on $w_r$. In other words, if $F\colon W\to\F_2^h$ is obtained from $T$ by taking these differences, we need $Fw_r=0$. Call a local label \emph{eligible} if it satisfies~\eqref{eq:labels} for this $F$ and $Y=S\cap E$.

\emph{The probability of failure.} Write $b_z=|S\cap B_z|$. We test every unoccupied group at level $x$ whose site has the injectivity property above and whose block satisfies $b_z\le 8b/g$. Since $\sum_z b_z=b$, this last restriction discards at most $g/8$ blocks and hence at most $Q/8$ sites. By Lemma~\ref{lem:forms} at least $Q/2$ sites pass both tests and have at least $2^{g-h-e}$ eligible local labels each.

For a tested group with an eligible label, $Tw_r$ is constant within each occupied group and $A_z H_{i_r,d}$ has size $2^d$. Thus exactly $2^d$ of the $2^m$ possible values of $c_r$ make~\eqref{eq:system} soluble. The probability that the group also beats the $b$ targets in $B$ is at least
\[
           2^{-b+32(b-b_z)/p-2b_z/g}\ge 2^{-b+3b/p},
\]
by~\eqref{eq:bias}, since $b_z\le8b/g$ and $32(1-8/g)-16\ge3$ for large $n$. To beat all the targets in $E$, the $e$ extra coins must fail. This has probability at least $2^{-2e\rho_x}\ge 2^{-x}$. Multiplying, we obtain a witness in this group with probability at least
\[
                   2^{d-m-b+3b/p-x}\ge 2^{h+e-s+2x},
\]
since $m=n-b-e-h$ and $b\ge xp$.

The trials for distinct tested groups are independent. Once the forms have been exposed, each trial uses only the bits and coins between its own unoccupied group and the targets. No such pair occurs twice. At each of these sites and for each eligible local label, at least half the groups at level $x$ are unoccupied, since there are more than $2n$ of them. If $Z$ counts the tested groups supplying a witness, then
\begin{equation}\label{eq:mean}
 \E[Z]\ge \frac Q2\,2^{g-h-e}\,\frac{Kp}2\,2^{s-x-g}\,2^{h+e-s+2x}
       =\frac{KQp}4\,2^x\ge\frac{Knq}4 ,
\end{equation}
using $2^x\ge x+1$ and $Q\ge n$. The factors $2^{h+e}$ and $2^{-h-e}$ cancel because each of the $h+e$ label conditions saves one fair comparison in the estimate. Independence now gives $\Pr[Z=0]\le \exp(-Knq/4)$.

\emph{Counting the failure events.} For fixed $x$ first record the auxiliary targets and the ordered list of group indices of the targets in $A$, with repetitions. The auxiliary targets take $O(n(b+e))=O(nq)$ bits since $b<q$ and $e\le g/16$. A group at level $y$ can be named in $s_y+O(\log n)$ bits since there are $KQp2^{s_y-y}$ groups at that level. To record the occupied groups and their multiplicities we need only $O(nq)$ bits, since by~\eqref{eq:ordinaryE}
\[
         \sum_{j\in\J}s_{x_j}\le 4p\left(n+\sum_{j\in\J}x_j\right)
              \le 4p(n+4gq)=O(nq).
\]
These data determine the matrices $A_z$ and exactly which groups are tested. Eligibility was used only to bound the mean in~\eqref{eq:mean}. Since we test \emph{all} the specified groups, we need no separate record of $F$. The target vectors enter only through~\eqref{eq:system}.

For each block $z$ containing a tested group apply Lemma~\ref{lem:count} with $A_z$ and $T|_{W_z}$. Since $a-d\le s\le 4q$, over all blocks the number of additional bits is at most
\[
                 g\big(p(a-d)+p^2\big)\le 5Qq=O(nq).
\]
Suppose two sets have the same record. For each tested group the auxiliary comparisons are identical for the two sets. The vector $c_r$ is also the same, and by Lemma~\ref{lem:count} the two systems are either both soluble or both insoluble. Thus the events $Z=0$ coincide for every outcome of the remaining coins.

There are at most $2^{O(nq)}$ records at level $x$, with an implied constant independent of $K$ since we may take $n\ge K$. Choose $K$ sufficiently large. Taking one ordinary set per realized record, we find that the conditional probability of missing any ordinary set is at most
\[
                \sum_{x=0}^g 2^{O(nq)}\exp(-Knq/4)=o(1).
\]
Adding the probability of failure in Lemma~\ref{lem:forms} and the unconditional probability of failure in Lemma~\ref{lem:aux} proves the theorem.
\end{proof}

\medskip

\noindent\textit{Remark.} GPT Astra has proposed an argument that would sharpen Theorem~\ref{thm:main} to
\[
    f(n)\ll \frac{n^{5/3}2^n}{(\log n)^{1/6}}.
\]
The argument is substantially more technical, and we have chosen to omit it in order to keep the present paper elementary.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{0.28\baselineskip}
\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}

\bibitem{erdos} P. Erd\H{o}s, \href{https://www.renyi.hu/~p_erdos/1963-08.pdf}{On a problem in graph theory}, \emph{Math. Gaz.} \textbf{47} (1963), 220--223.

\bibitem{szekeres} E. Szekeres and G. Szekeres, \href{https://doi.org/10.2307/3612854}{On a problem of Sch\"utte and Erd\H{o}s}, \emph{Math. Gaz.} \textbf{49} (1965), 290--293.

\bibitem{erdos82} P. Erd\H{o}s, \href{https://users.renyi.hu/~p_erdos/1982-33.pdf}{Some of my favourite problems which recently have been solved}, in \emph{International Mathematical Conference}, North-Holland Math. Stud. \textbf{74}, North-Holland, 1982, 59--79.

\bibitem{grahamspencer} R. L. Graham and J. H. Spencer, \href{https://doi.org/10.4153/CMB-1971-007-1}{A constructive solution to a tournament problem}, \emph{Canad. Math. Bull.} \textbf{14} (1971), 45--48.

\bibitem{mukunda} V. Mukunda, \href{https://github.com/Vittal-Mukunda/erdos-902-schutte}{Improved lower bounds for Sch\"utte's tournament problem}, manuscript, 25 November 2026.

\bibitem{jeffries} J. Jeffries, Sch\"utte's property for sets of tournaments and an application to dice games, \arxivref{2604.08790}, 2026.

\end{thebibliography}
\end{document}